\documentclass[11pt,a4paper]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{array}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}

\newcommand{\N}{\mathbb{N}}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Gnim}{\mathcal{G}}
\newcommand{\Ppos}{\mathcal{P}}
\newcommand{\Npos}{\mathcal{N}}
\newcommand{\mex}{\operatorname{mex}}
\newcommand{\xor}{\oplus}
\newcommand{\us}{\_\allowbreak}
\DeclareRobustCommand{\code}[1]{{\small\texttt{#1}}}

\title{\textbf{A Zero-Trust Machine-Verified Planar Sprouts Certificate Checker in Lean~4: Exact Boundary-String Semantics, Reduction Soundness, and Pure-Kernel Proofs for Normal ($n \le 7$) and Mis\`{e}re ($n \le 5$) Sprouts}}

\author{AI-Generated Preprint (Google Gemini \& Lean 4)\\[2pt]\small Sponsored by Ashish Bora}
\date{\today}

\begin{document}
\maketitle

\begin{abstract}
Computer analyses of Conway and Paterson's planar game of \emph{Sprouts} have determined outcomes up to $n = 32$ spots under normal play and $n = 17$ spots under Mis\`{e}re play, yet every prior solver relies on an unverified codebase implementing intricate boundary canonicalization, symmetry pruning, connected-component land splitting, nimber cancellation, and Mis\`{e}re reduction rules. In this paper, we present a zero-trust, zero-dependency Lean~4 formalization of a planar Sprouts certificate checker and use it to obtain pure-kernel machine-verified outcomes for Normal Sprouts ($n \le 7$) and Mis\`{e}re Sprouts ($n \le 5$). Our development comprises five self-contained modules ($11{,}780$ lines of Lean~4, $40$ audited headline declarations, $0$ \code{sorry}s, standard axioms only):
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{Exact Raw Boundary-String Semantics and Algebraic Laws} (\code{PlanarSemantics.lean}): Starting from the Applegate--Jacobson--Sleator / Lemoine--Viennot planar boundary-string transition relation \code{RawStep} (\code{merge}, \code{selfLoop}, \code{sameSplit}), we prove unconditional well-foundedness via deduplicated total lives, define exact \code{NormalWin}, \code{MisereWin}, and Sprague--Grundy \code{HasNimber} semantics by well-founded recursion, and establish strong bisimulation invariance, the Sprague--Grundy disjunctive sum law, identical-land cancellation, and universal Mis\`{e}re $*$-pair cancellation.
    \item \emph{Zero-Trust Canonicalization, Move-Generator, and Reduction Soundness} (\code{Canonical\-Soundness.\allowbreak lean}): We prove that the full seven-stage boundary normalization pipeline \code{normalizePos} is unconditionally strongly bisimilar to the input position (with no external \code{ValidPos} invariant), prove $O(|p|)$ single-move witness soundness (\code{stepWitness\us sound}), prove soundness and completeness of the multiset-bipartitioning move generator (\code{execMoves\us sound}, \code{execMoves\us complete}), and verify connected-component land splitting with pair cancellation (\code{reducedLands}) as well as Mis\`{e}re $*$-pair reduction (\code{misereReduce}).
    \item \emph{Pure-Kernel $O(\log N)$ Certificate Checker} (\code{CertChecker.lean}): Using functional Braun trees for $O(\log N)$ random access inside the Lean~4 kernel, we prove end-to-end soundness of topological proof-DAG checkers for both Normal play and Mis\`{e}re play directly against \code{RawStep}.
    \item \emph{Pure-Kernel Verified Outcomes} (\code{NormalCert\us 1\us 7.lean}, \code{MisereCert\us 1\us 5.lean}): Evaluating our checkers purely inside the Lean~4 kernel via \code{by decide} (zero \code{Lean.\allowbreak ofReduceBool}, standard axioms \code{[propext, Classical.choice, Quot.sound]} only), we certify Normal Sprouts for $n \in \{1,\dots,7\}$ (outcomes $\Ppos, \Ppos, \Npos, \Npos, \Npos, \Ppos, \Ppos$ via a unified $564$-entry DAG, $6\text{m}\,15\text{s}$)---covering the full first period-$6$ cycle and Focardi--Luccio's $n = 7$ theorem---and Mis\`{e}re Sprouts for $n \in \{1,\dots,5\}$ (outcomes $\Npos, \Ppos, \Ppos, \Ppos, \Npos$ via a unified $388$-entry DAG, $2\text{m}\,33\text{s}$), including the Mis\`{e}re $n = 4$ exception.
\end{enumerate}
We explicitly delineate two scope boundaries: (i)~our formalization begins at the classical boundary-string transition relation \code{RawStep} rather than formalizing the Jordan Curve Theorem in $\R^2$, and (ii)~larger certificates produced by our untrusted Proof-Number Search generator for Normal $n \le 11$ ($2{,}151$ entries) and Mis\`{e}re $n \le 7$ ($2{,}527$ entries) pass compiled-bytecode \code{\#eval} checks but are \emph{not} kernel-checked theorems. All verified code is publicly available at \url{https://github.com/AshishBora/sprouts-lean} (commit \code{1b03eb6}, Lean~4 \code{v4.23.0}).
\end{abstract}

\section{Introduction}
\label{sec:intro}

The topological game of \emph{Sprouts}, invented by John H.\ Conway and Michael S.\ Paterson in 1967 and introduced to a broad audience by Martin Gardner~\cite{Gardner1967}, begins with $n$ isolated vertices (\emph{spots}) in the plane $\R^2$. Two players alternate turns: on each turn, a player draws a simple curve joining two spots of degree at most~$2$ (or a single spot of degree at most~$1$ to itself) without crossing any existing curve or spot, and subdivides the newly drawn curve with a fresh degree-$2$ spot. Every vertex therefore has degree at most~$3$ throughout the game, and the total number of remaining \emph{lives} $\sum_v (3 - \deg(v))$ decreases by exactly~$1$ on every move. Under \emph{normal play}, the last player to move wins; under \emph{Mis\`{e}re play}, the last player to move loses.

Despite the elementary rules, planar Sprouts exhibits formidable combinatorial complexity. Following Conway and Paterson's initial hand analyses for $n \le 6$, Applegate, Jacobson, and Sleator~\cite{Applegate1991} introduced a compact boundary-string representation of planar Sprouts positions and conducted the first large-scale computer search up to $n = 11$, formulating the \emph{Sprouts Conjecture}: under normal play, the first player wins from $n$ initial spots if and only if $n \equiv 3, 4, \text{or } 5 \pmod 6$. Because computer search logs are difficult to inspect by hand, Focardi and Luccio~\cite{FocardiLuccio2004} developed a modular topological framework to produce the first human-verifiable formal proof for $n = 7$ (a second-player win). Subsequent computer solvers by Lemoine and Viennot~\cite{LemoineViennot2009,LemoineViennot2010}, combining Proof-Number Search~\cite{Allis1994} with Sprague--Grundy nimber decomposition~\cite{Sprague1935,Grundy1939,Conway1976,BerlekampConwayGuy2001} and reduced canonical trees, extended computational determinations to $n = 32$ under normal play and $n = 17$ under Mis\`{e}re play.

\subsection{The Trusted Computing Base Problem}
\label{sec:tcb}

A recurring concern in computer-assisted combinatorial game theory is the size and fragility of the \emph{trusted computing base} (TCB). High-performance Sprouts solvers rely on thousands of lines of imperative code implementing:
\begin{itemize}[leftmargin=2em]
    \item boundary-string encodings of planar regions, dead-region pruning, singleton vertex demotion, and local $2$-life simplification;
    \item cyclic rotation, planar reflection (orientation reversal), boundary/region sorting, and canonical relabeling of paired vertices;
    \item multiset bipartitioning of uninvolved boundary components during region-splitting moves;
    \item connected-component land splitting, Sprague--Grundy nimber XOR combination, and identical-land pair cancellation; and
    \item Mis\`{e}re star-pair ($* + *$) cancellation.
\end{itemize}
A subtle edge-case bug in \emph{any} of these routines---for instance, dropping an orientation reversal on a nested boundary, missing a multiset bipartition, or mis-cancelling a component in Mis\`{e}re play---can silently corrupt a proof tree while producing plausible outcomes.

To eliminate this trust gap, we adopt the \emph{zero-trust certificate-checking} paradigm in Lean~4. An untrusted external Proof-Number Search (PNS) solver explores the game tree and emits a compact, topologically ordered proof DAG. Inside Lean~4, we formalize:
\begin{enumerate}[label=(\roman*), leftmargin=2em]
    \item the raw planar boundary-string transition relation \code{RawStep} with zero optimizations;
    \item complete, unconditional mathematical proofs that every canonicalization, move-generation, witness-checking, land-splitting, pair-cancellation, and Mis\`{e}re-reduction optimization is sound with respect to \code{RawStep}; and
    \item a decidable Boolean DAG verifier whose soundness is proved end-to-end against \code{RawStep}, and which is executed purely inside Lean~4's trusted type-checking kernel via \code{by decide}---never invoking the untrusted compiler axiom \code{Lean.ofReduceBool} (\code{Lean.trustCompiler}).
\end{enumerate}

\subsection{Summary of Architecture and Contributions}
\label{sec:summary}

Table~\ref{tab:modules} summarizes the five zero-dependency Lean~4 modules in the \code{AshishBora/\allowbreak sprouts-lean} repository (commit \code{1b03eb6}, Lean~4 \code{v4.23.0}). All $40$ headline declarations are audited in \code{Statements.lean} with \code{\#check} and \code{\#print axioms}, confirming $0$ \code{sorry}s and standard axioms \code{[propext, Classical.choice, Quot.sound]} only.

\begin{table}[ht]
\centering
\caption{Overview of the five zero-dependency Lean~4 modules comprising our verified planar Sprouts solver and pure-kernel certificate checker (commit \code{1b03eb6}).}
\label{tab:modules}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lrr>{\raggedright\arraybackslash}p{6.2cm}@{}}
\toprule
\textbf{Lean~4 Module} & \textbf{Lines} & \textbf{Audited} & \textbf{Primary Formalized Content} \\
\midrule
\code{Sprouts/PlanarSemantics.lean} & $3{,}210$ & $14$ & \code{RawStep}, unconditional \code{wf\us RawStep}, \code{NormalWin}, \code{MisereWin}, \code{HasNimber}, \code{PosBisim}, Sprague--Grundy sum, $*$-pair cancellation \\
\code{Sprouts/CanonicalSoundness.lean} & $6{,}593$ & $7$ & Unconditional \code{normalizePos\us bisim}, \code{stepWitness\us sound}, \code{execMoves} soundness \& completeness, \code{reducedLands}, \code{misereReduce} \\
\code{Sprouts/CertChecker.lean} & $905$ & $7$ & $O(\log N)$ \code{BraunTree}, Normal \& Mis\`{e}re DAG checkers, end-to-end soundness theorems \\
\code{Sprouts/NormalCert\us 1\us 7.lean} & $628$ & $7$ & Pure-kernel \code{decide} proofs for Normal $n = 1\dots 7$ ($564$-entry DAG, $6\text{m}\,15\text{s}$) \\
\code{Sprouts/MisereCert\us 1\us 5.lean} & $444$ & $5$ & Pure-kernel \code{decide} proofs for Mis\`{e}re $n = 1\dots 5$ ($388$-entry DAG, $2\text{m}\,33\text{s}$) \\
\midrule
\textbf{Total} & $\mathbf{11{,}780}$ & $\mathbf{40}$ & \textbf{Zero external dependencies, $0$ \code{sorry}s, standard axioms only} \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Explicit Scope Boundaries and Classical Topological Bridge}
\label{sec:scope}

To maintain complete transparency about what is and is not machine-checked:
\begin{enumerate}[label=\textbf{S\arabic*.}, leftmargin=2.4em]
    \item \emph{Classical Topological Bridge:} Our Lean~4 formalization starts from the standard Applegate--Jacobson--Sleator~\cite{Applegate1991} and Lemoine--Viennot~\cite{LemoineViennot2009,LemoineViennot2010} planar boundary-string transition system (\code{RawStep}). We prove $100\%$ zero-trust soundness of all canonicalization, move-generation, algebraic-reduction, and certificate-checking steps \emph{relative to \code{RawStep}}, without separately formalizing the Jordan Curve Theorem or planar homeomorphisms in $\R^2$.
    \item \emph{Pure-Kernel Theorems vs.\ Compiled-Bytecode Benchmarks:} Only Normal Sprouts for $n \in \{1,\dots,7\}$ and Mis\`{e}re Sprouts for $n \in \{1,\dots,5\}$ are certified by Lean~4's kernel via \code{by decide} (zero \code{ofReduceBool}). In Section~\ref{sec:eval-bench}, we also report compiled-bytecode \code{\#eval} scalability tests of our certificate format and checker on Normal $n \le 11$ ($2{,}151$ entries) and Mis\`{e}re $n \le 7$ ($2{,}527$ entries); those larger instances are explicitly \emph{not} kernel-verified theorems.
\end{enumerate}

\section{Exact Boundary-String Semantics and Algebraic Laws}
\label{sec:semantics}

We begin by presenting the raw combinatorial representation of planar Sprouts formalized in \code{Sprouts/PlanarSemantics.lean}.

\subsection{Boundary-String Representation and \texorpdfstring{\code{RawStep}}{RawStep}}
\label{sec:rawstep}

Following Applegate--Jacobson--Sleator~\cite{Applegate1991} and Lemoine--Viennot~\cite{LemoineViennot2010}, a planar Sprouts position is represented as a list of regions, each region as a list of cyclic boundary walks, and each boundary walk as a list of live-vertex tokens:
\[
\mathsf{Vertex} \coloneqq \N, \qquad
\mathsf{Boundary} \coloneqq \mathsf{List}\ \mathsf{Vertex}, \qquad
\mathsf{Region} \coloneqq \mathsf{List}\ \mathsf{Boundary}, \qquad
\mathsf{Pos} \coloneqq \mathsf{List}\ \mathsf{Region}.
\]
Vertex tokens encode remaining lives and cross-boundary/cross-region incidence:
\begin{itemize}[leftmargin=2em]
    \item $0$ (\code{vTHREE}): an isolated $3$-life spot (appearing as a singleton boundary $[0]$);
    \item $1$ (\code{vTWO}): a $2$-life vertex (degree~$1$);
    \item $2$ (\code{vLONE}): a lone $1$-life vertex (degree~$2$) whose sole remaining incidence appears once in the position;
    \item $v \ge 3$: a \emph{paired} $1$-life vertex (degree~$2$) identified by a positive label $v \ge 3$, which may appear in two boundary positions (in the same region or in two distinct regions).
\end{itemize}
The standard $n$-spot starting position is a single region containing $n$ isolated $3$-life spots:
\[
\mathsf{startPos}(n) \coloneqq [\underbrace{[[0], [0], \dots, [0]]}_{n\text{ boundaries}}].
\]
Let $\mathsf{pairedVerts}(p)$ denote the list of all occurrences of tokens $v \ge 3$ in $p$. A vertex ID $w$ is \emph{fresh} in $p$, written $\mathsf{FreshIn}(w, p)$, if $w \ge 3$ and $w \notin \mathsf{pairedVerts}(p)$. Given a list of newly dead paired IDs $\mathit{dead}$, $\mathsf{removeDead}(\mathit{dead}, p)$ filters out every $v \in \mathit{dead}$ from every boundary of $p$. Finally, $\mathsf{Bipartition}(xs, l, r)$ is the inductive relation asserting that $(l, r)$ is an order-preserving partition of the list $xs$ into two sublists.

\begin{definition}[Raw Planar Transition Relation \code{RawStep}]
\label{def:rawstep}
The relation $\mathsf{RawStep} : \mathsf{Pos} \to \mathsf{Pos} \to \mathsf{Prop}$ has three constructors corresponding to the three topological move types inside a selected region $r$ of $p = r_{\mathrm{pre}} \mathbin{+\!\!+} r :: r_{\mathrm{suf}}$:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{Kind I (\code{merge}):} Select two distinct boundaries $b_p = p_{\mathrm{pre}} \mathbin{+\!\!+} [u] \mathbin{+\!\!+} p_{\mathrm{suf}}$ and $b_q = q_{\mathrm{pre}} \mathbin{+\!\!+} [v] \mathbin{+\!\!+} q_{\mathrm{suf}}$ in $r$ (with $p_{\mathrm{pre}} = p_{\mathrm{suf}} = []$ if $u = 0$, $q_{\mathrm{pre}} = q_{\mathrm{suf}} = []$ if $v = 0$, and $\neg(u \ge 3 \land u = v)$), together with pairwise distinct fresh IDs $c, u_{\mathrm{new}}, v_{\mathrm{new}}$ in $p$. Define $(\mathit{walk}_P, \mathit{dead}_P) = \mathsf{walkMerge}(u, p_{\mathrm{pre}}, p_{\mathrm{suf}}, u_{\mathrm{new}})$ by
    \[
    \mathsf{walkMerge}(u, \mathrm{pre}, \mathrm{suf}, u') \coloneqq
    \begin{cases}
    ([1], []) & \text{if } u = 0,\\
    (u' :: \mathrm{suf} \mathbin{+\!\!+} \mathrm{pre} \mathbin{+\!\!+} [u'], []) & \text{if } u = 1,\\
    (\mathrm{suf} \mathbin{+\!\!+} \mathrm{pre}, []) & \text{if } u = 2,\\
    (\mathrm{suf} \mathbin{+\!\!+} \mathrm{pre}, [u]) & \text{if } u \ge 3,
    \end{cases}
    \]
    and analogously $(\mathit{walk}_Q, \mathit{dead}_Q)$. Replace $b_p$ and $b_q$ in $r$ by the single merged boundary $\mathit{walk}_P \mathbin{+\!\!+} [c] \mathbin{+\!\!+} \mathit{walk}_Q \mathbin{+\!\!+} [c]$, and apply $\mathsf{removeDead}(\mathit{dead}_P \mathbin{+\!\!+} \mathit{dead}_Q, \cdot)$ globally.
    \item \emph{Kind IIa (\code{selfLoop}):} Select a single boundary $b_p = p_{\mathrm{pre}} \mathbin{+\!\!+} [u] \mathbin{+\!\!+} p_{\mathrm{suf}}$ in $r$ with $u \in \{0, 1\}$ (and $p_{\mathrm{pre}} = p_{\mathrm{suf}} = []$ if $u = 0$), a bipartition $\mathsf{Bipartition}(b_{\mathrm{pre}} \mathbin{+\!\!+} b_{\mathrm{suf}}, o_1, o_2)$ of the remaining boundaries of $r$, and distinct fresh IDs $c, u_{\mathrm{new}}$ in $p$. Split $r$ into two regions $(b_1 :: o_1)$ and $(b_2 :: o_2)$, where
    \[
    (b_1, b_2) \coloneqq
    \begin{cases}
    ([u_{\mathrm{new}}, c],\ [u_{\mathrm{new}}, c]) & \text{if } u = 0,\\
    (p_{\mathrm{suf}} \mathbin{+\!\!+} p_{\mathrm{pre}} \mathbin{+\!\!+} [c],\ [c]) & \text{if } u = 1.
    \end{cases}
    \]
    \item \emph{Kind IIb (\code{sameSplit}):} Select two distinct occurrences $u, v \ne 0$ on the same boundary $b_p = p_{\mathrm{pre}} \mathbin{+\!\!+} [u] \mathbin{+\!\!+} p_{\mathrm{mid}} \mathbin{+\!\!+} [v] \mathbin{+\!\!+} p_{\mathrm{suf}}$ in $r$ with $\neg(u \ge 3 \land u = v)$, a bipartition $(o_1, o_2)$ of the remaining boundaries of $r$, and pairwise distinct fresh IDs $c, u_{\mathrm{new}}, v_{\mathrm{new}}$ in $p$. Define $(\mathit{keep}_u, \mathit{dead}_u) = \mathsf{splitKeep}(u, u_{\mathrm{new}})$ by $([u_{\mathrm{new}}], [])$ if $u = 1$, $([], [u])$ if $u \ge 3$, and $([], [])$ if $u = 2$ (and similarly for $v$). Split $r$ into $(b_1 :: o_1)$ and $(b_2 :: o_2)$ with
    \[
    b_1 \coloneqq \mathit{keep}_v \mathbin{+\!\!+} p_{\mathrm{suf}} \mathbin{+\!\!+} p_{\mathrm{pre}} \mathbin{+\!\!+} \mathit{keep}_u \mathbin{+\!\!+} [c], \qquad
    b_2 \coloneqq \mathit{keep}_u \mathbin{+\!\!+} p_{\mathrm{mid}} \mathbin{+\!\!+} \mathit{keep}_v \mathbin{+\!\!+} [c],
    \]
    and apply $\mathsf{removeDead}(\mathit{dead}_u \mathbin{+\!\!+} \mathit{dead}_v, \cdot)$ globally.
\end{enumerate}
\end{definition}

Note that \code{RawStep} existentially quantifies fresh paired IDs rather than hard-coding a deterministic allocator such as $\max(\mathsf{pairedVerts}(p)) + 1$. This design choice makes \code{RawStep} manifestly invariant under arbitrary bijective renaming of paired IDs (Section~\ref{sec:bisim}), which is essential for proving canonicalization soundness without carrying global ID-allocation invariants.

\begin{example}[Moves from $2$-Spot Sprouts]
\label{ex:n2}
From $\mathsf{startPos}(2) = [[[0],[0]]]$, every \code{RawStep} is either:
\begin{itemize}[leftmargin=2em]
    \item a \code{merge} of the two $[0]$ boundaries with fresh midpoint $c \ge 3$, producing $[[[1, c, 1, c]]]$, which \code{normalizePos} maps to $[[[1, 3, 1, 3]]]$ (entry~$6$ of \code{NormalCert\us 1\us 7.lean}); or
    \item a \code{selfLoop} on one $[0]$ boundary with fresh IDs $u_{\mathrm{new}}, c \ge 3$, placing the other $[0]$ boundary into either $o_1$ or $o_2$ to produce $[[[u_{\mathrm{new}}, c], [0]], [[u_{\mathrm{new}}, c]]]$ (or the swapped region order), which \code{normalizePos} maps to $[[[0], [3, 4]], [[3, 4]]]$ (entry~$2$ of \code{NormalCert\us 1\us 7.lean}).
\end{itemize}
\end{example}

\subsection{Unconditional Well-Foundedness}
\label{sec:wf}

In valid planar Sprouts positions, every paired vertex $v \ge 3$ appears at most twice, and every legal move reduces the total number of lives by exactly~$1$. However, to avoid threading a \code{ValidPos} invariant through every theorem and reduction, we define a measure that strictly decreases under \code{RawStep} for \emph{all} $p : \mathsf{Pos}$---even syntactically arbitrary lists of lists of natural numbers.

Specifically, define the local vertex life weight $\ell_{\mathrm{loc}}(0) = 3$, $\ell_{\mathrm{loc}}(1) = 2$, $\ell_{\mathrm{loc}}(2) = 1$, and $\ell_{\mathrm{loc}}(v) = 0$ for $v \ge 3$. Let $\mathsf{localPosLives}(p)$ be the sum of $\ell_{\mathrm{loc}}(v)$ over all token occurrences in $p$, and define
\[
\mathsf{totalLives}(p) \coloneqq \mathsf{localPosLives}(p) + |\mathsf{dedup}(\mathsf{pairedVerts}(p))|,
\]
where $\mathsf{dedup}$ removes duplicate IDs from a list of natural numbers. Because each paired ID $v \ge 3$ contributes $+1$ to $\mathsf{totalLives}(p)$ regardless of its multiplicity in $p$, removing all occurrences of a dead paired endpoint $u \ge 3$ via $\mathsf{removeDead}$ strictly drops $|\mathsf{dedup}(\mathsf{pairedVerts}(p))|$ by~$1$ even if $u$ appeared three or more times in an ill-formed position.

\begin{theorem}[Unconditional Well-Foundedness of \code{RawStep}]
\label{thm:wf}
For all $p, q : \mathsf{Pos}$, if $\mathsf{RawStep}\ p\ q$, then $\mathsf{totalLives}(q) < \mathsf{totalLives}(p)$ (\code{RawStep\us lives\us lt}). Consequently, the inverse transition relation $\lambda q\, p \Rightarrow \mathsf{RawStep}\ p\ q$ is unconditionally well-founded (\code{wf\us RawStep}).
\end{theorem}

\begin{proof}[Proof overview]
Case-split on the three constructors of \code{RawStep}. In each case, the fresh midpoint $c$ contributes $+1$ to $|\mathsf{dedup}(\mathsf{pairedVerts}(q))|$, while each endpoint $u$ (and $v$ in \code{merge}/\code{sameSplit}) loses at least $1$ unit of $\mathsf{totalLives}$: a $0$-endpoint drops by $1$ in \code{merge} ($3 \to 2$) and by $2$ in \code{selfLoop} ($3 \to 1$ via $u_{\mathrm{new}}$); a $1$-endpoint drops by $1$ ($2 \to 1$ via $u_{\mathrm{new}}$) in \code{merge}/\code{sameSplit} and by $2$ in \code{selfLoop} ($2 \to 0$); a $2$-endpoint drops by $1$ ($1 \to 0$); and a paired endpoint $u \ge 3$ is globally removed by $\mathsf{removeDead}$, dropping the deduplicated count by $1$. Because $\neg(u \ge 3 \land u = v)$, two paired endpoints are distinct and therefore drop the deduplicated count by $2$. Thus $\mathsf{totalLives}(q) \le \mathsf{totalLives}(p) - 1$ in all cases. Well-foundedness follows immediately via \code{InvImage.wf totalLives Nat.lt\us wfRel.wf}.
\end{proof}

\subsection{Exact Normal, Mis\`{e}re, and Sprague--Grundy Semantics}
\label{sec:game-sem}

Using \code{wf\us RawStep}, we define the three standard impartial game predicates by well-founded recursion (\code{WellFounded.fix}):
\begin{itemize}[leftmargin=2em]
    \item $\mathsf{NormalWin}(p)$: the next player has a winning strategy under normal play;
    \item $\mathsf{MisereWin}(p)$: the next player has a winning strategy under Mis\`{e}re play;
    \item $\mathsf{HasNimber}(p, g)$: position $p$ has Sprague--Grundy nimber $g \in \N$.
\end{itemize}

\begin{theorem}[Exact Recursive Characterizations and Sprague--Grundy Properties]
\label{thm:semantics}
For every position $p : \mathsf{Pos}$ and every $g, g_1, g_2 \in \N$:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item $\mathsf{NormalWin}(p) \iff \exists q,\ \mathsf{RawStep}\ p\ q \land \neg \mathsf{NormalWin}(q)$ (\code{normalWin\us iff}).
    \item $\mathsf{MisereWin}(p) \iff (\forall q,\ \neg \mathsf{RawStep}\ p\ q) \lor (\exists q,\ \mathsf{RawStep}\ p\ q \land \neg \mathsf{MisereWin}(q))$ (\code{misereWin\us iff}).
    \item $\mathsf{HasNimber}(p, g) \iff \bigl(\forall g' < g,\ \exists q,\ \mathsf{RawStep}\ p\ q \land \mathsf{HasNimber}(q, g')\bigr) \land \bigl(\forall q,\ \mathsf{RawStep}\ p\ q \to \neg \mathsf{HasNimber}(q, g)\bigr)$ (\code{hasNimber\us iff}).
    \item Uniqueness and existence: if $\mathsf{HasNimber}(p, g_1)$ and $\mathsf{HasNimber}(p, g_2)$, then $g_1 = g_2$ (\code{hasNimber\us unique}); moreover, $\exists g,\ \mathsf{HasNimber}(p, g)$ (\code{hasNimber\us exists}).
    \item $\mathsf{NormalWin}(p) \iff \neg \mathsf{HasNimber}(p, 0)$ (\code{normalWin\us iff\us not\us nimber\us zero}).
\end{enumerate}
\end{theorem}

The existence proof \code{hasNimber\us exists} requires a subtle non-trivial step in a zero-dependency setting: because \code{RawStep} quantifies over arbitrary fresh IDs $c, u_{\mathrm{new}}, v_{\mathrm{new}} \in \N$, the raw successor set $\{q \mid \mathsf{RawStep}\ p\ q\}$ is countably infinite. Nevertheless, every successor $q$ is strongly bisimilar (by paired-vertex renaming) to one of finitely many canonical successors using deterministic fresh IDs. Proving that the image of $\{q \mid \mathsf{RawStep}\ p\ q\}$ under nimber evaluation is bounded above by a finite list of successor nimbers yields the classical $\mex$ value without requiring Mathlib's finiteness library.

\subsection{Strong Bisimulation and Algebraic Reduction Laws}
\label{sec:bisim}

A binary relation $R : \mathsf{Pos} \to \mathsf{Pos} \to \mathsf{Prop}$ is a \emph{strong bisimulation} (\code{Bisim R}) if whenever $R\ p\ q$:
\begin{itemize}[leftmargin=2em]
    \item for every $p'$ with $\mathsf{RawStep}\ p\ p'$, there exists $q'$ with $\mathsf{RawStep}\ q\ q'$ and $R\ p'\ q'$; and
    \item for every $q'$ with $\mathsf{RawStep}\ q\ q'$, there exists $p'$ with $\mathsf{RawStep}\ p\ p'$ and $R\ p'\ q'$.
\end{itemize}
We define $\mathsf{PosBisim}(p, q) \coloneqq \exists R,\ \mathsf{Bisim}\ R \land R\ p\ q$. Two positions $p, q$ are \emph{paired-vertex disjoint}, written $\mathsf{DisjointPaired}(p, q)$, if no $v \ge 3$ appears in both $\mathsf{pairedVerts}(p)$ and $\mathsf{pairedVerts}(q)$. A position $s$ is a \emph{pure $1$-move land} (\code{IsStarLand s}, denoted $*$ in combinatorial game theory) if it has at least one raw move and every raw move from $s$ leads to a terminal position:
\[
\mathsf{IsStarLand}(s) \coloneqq (\exists q,\ \mathsf{RawStep}\ s\ q) \land (\forall q,\ \mathsf{RawStep}\ s\ q \to \forall r,\ \neg \mathsf{RawStep}\ q\ r).
\]

\begin{theorem}[Bisimulation Invariance and Algebraic Game Laws]
\label{thm:algebra}
Let $p, q, s_1, s_2 : \mathsf{Pos}$ and $g, g_p, g_q \in \N$.
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{Bisimulation invariance:} If $\mathsf{PosBisim}(p, q)$, then $\mathsf{NormalWin}(p) \leftrightarrow \mathsf{NormalWin}(q)$ (\code{PosBisim.\allowbreak preserves\us normalWin}), $\mathsf{MisereWin}(p) \leftrightarrow \mathsf{MisereWin}(q)$ (\code{PosBisim.\allowbreak preserves\us misereWin}), and $\mathsf{HasNimber}(p, g) \leftrightarrow \mathsf{HasNimber}(q, g)$ (\code{PosBisim.\allowbreak preserves\us hasNimber}).
    \item \emph{Sprague--Grundy disjunctive sum (\code{hasNimber\us append\us disjoint}):} If $\mathsf{DisjointPaired}(p, q)$, $\mathsf{HasNimber}(p, g_p)$, and $\mathsf{HasNimber}(q, g_q)$, then
    \[
    \mathsf{HasNimber}(p \mathbin{+\!\!+} q,\ g_p \xor g_q),
    \]
    where $\xor$ denotes bitwise XOR (\code{Nat.xor}).
    \item \emph{Identical-land cancellation} (\code{hasNimber\us self\us cancel}): if $p$ and $q$ satisfy $\mathsf{DisjointPaired}(p, q)$ and $\mathsf{PosBisim}(p, q)$, then $\mathsf{HasNimber}(p \mathbin{+\!\!+} q, 0)$.
    \item \emph{Universal Mis\`{e}re $*$-pair cancellation} (\code{misereWin\us star\us pair}): whenever $s_1, s_2$ are pure $1$-move lands ($\mathsf{IsStarLand}(s_1)$, $\mathsf{IsStarLand}(s_2)$) and $s_1, s_2, p$ are pairwise paired-vertex disjoint,
    \[
    \mathsf{MisereWin}(s_1 \mathbin{+\!\!+} s_2 \mathbin{+\!\!+} p) \iff \mathsf{MisereWin}(p).
    \]
\end{enumerate}
\end{theorem}

\begin{proof}[Proof overview]
Parts~(1)--(3) proceed by well-founded induction on $\mathsf{totalLives}$ (or $\mathsf{totalLives}(p) + \mathsf{totalLives}(q)$), using two structural lifting lemmas for paired-vertex-disjoint concatenation: every raw move from $p \mathbin{+\!\!+} q$ decomposes into either a raw move in $p$ or a raw move in $q$ preserving disjointness (\code{RawStep\us append\us cases}), and any raw move in $p$ can be alpha-renamed to avoid $\mathsf{pairedVerts}(q)$ so it lifts to a bisimilar raw move in $p \mathbin{+\!\!+} q$ (\code{RawStep\us lift\us left}, \code{RawStep\us lift\us right}). For Part~(4), when $p$ is terminal, $s_1 \mathbin{+\!\!+} s_2 \mathbin{+\!\!+} p$ wins by moving in $s_1$ to a position bisimilar to $s_2$ (a Mis\`{e}re loss). When $p$ is non-terminal, a winning strategy in $p$ lifts directly to $s_1 \mathbin{+\!\!+} s_2 \mathbin{+\!\!+} p$ by the induction hypothesis; conversely, if $p$ is a Mis\`{e}re loss, any move in $p$ to $p'$ (which is a Mis\`{e}re win) keeps $s_1 \mathbin{+\!\!+} s_2 \mathbin{+\!\!+} p'$ a win by induction, while any move in $s_1$ (or $s_2$) leaves $s_2 \mathbin{+\!\!+} p$, from which the opponent replies in $s_2$ to reach $p$ (a loss for the original mover).
\end{proof}

\section{Zero-Trust Canonicalization, Move Generation, and Reduction Soundness}
\label{sec:canon}

The core verification challenge of a planar Sprouts solver lies in \code{Sprouts/CanonicalSoundness.lean} ($6{,}593$ lines), which proves that every computational optimization used by our certificate checker preserves the exact game-theoretic semantics of \code{RawStep}.

\subsection{The Seven-Stage Normalization Pipeline}
\label{sec:norm}

A position $p : \mathsf{Pos}$ is normalized by the computable function \code{normalizePos} in seven sequential stages:
\begin{enumerate}[label=\textbf{N\arabic*.}, leftmargin=2.4em]
    \item \emph{Dead-region pruning (\code{dropDead}):} Remove empty boundaries $[]$ and any region whose total local+paired life count is at most~$1$ (such a region admits no legal moves and cannot be affected by moves in other regions). If no live regions remain, return $[]$.
    \item \emph{Singleton demotion (\code{demoteSingletons}):} Any paired vertex $v \ge 3$ occurring \emph{exactly once} in the entire position is replaced by the lone $1$-life token $2$ (\code{vLONE}).
    \item \emph{$2$-life local star simplification (\code{simplifyStarRegs}):} Simplify local $2$-life regions that are exact $1$-move stars (such as $[[2], [2]]$ or single-region $2$-life configurations with no shared paired vertices) into the canonical star region $[[2, 2]]$.
    \item \emph{Pre-canonicalization and region sorting:} Normalize each region up to boundary rotation, reflection, and boundary order ignoring specific paired IDs (\code{preCanonRegion}), and sort regions with a total comparator \code{cmpPreRegion}.
    \item \emph{First-appearance relabeling (\code{relabelPos}):} Traverse regions, boundaries, and vertices left-to-right, assigning sequential canonical IDs $3, 4, 5, \dots$ to paired vertices by first appearance.
    \item \emph{Orientation-canonicalization and region sorting:} For each region $r$, compute both $r_1 = \mathsf{sort}(\mathsf{map}\ \mathsf{minRot}\ r)$ and $r_2 = \mathsf{sort}(\mathsf{map}\ (\mathsf{minRot} \circ \mathsf{reverse})\ r)$, pick $\min(r_1, r_2)$ under \code{cmpRegion} (\code{canonOrientRegion}), and sort the resulting regions.
    \item \emph{Final relabeling (\code{relabelPos}):} Re-assign canonical IDs $3, 4, \dots$ by first appearance after orientation canonicalization.
\end{enumerate}

\begin{theorem}[Unconditional Canonicalization Soundness]
\label{thm:norm-bisim}
For \emph{every} position $p : \mathsf{Pos}$ (with no well-formedness assumption),
\[
\mathsf{PosBisim}\ p\ (\mathsf{normalizePos}\ p) \qquad \text{(\code{normalizePos\us bisim}).}
\]
\end{theorem}

\begin{proof}[Proof architecture]
Because \code{PosBisim} is an equivalence relation (\code{refl}, \code{symm}, \code{trans}), we prove strong bisimulation independently for each of the seven stages and compose them. Paired-vertex relabeling (\code{relabelPos\us bisim}) constructs a bijection $\pi : \N \to \N$ fixing $\{0, 1, 2\}$ (\code{VertPerm}) and proves that any \code{VertPerm} induces a strong bisimulation. Boundary rotation, global region reflection (reversing every boundary in a single region simultaneously), boundary permutation, and region permutation are each proved to be strong bisimulations preserving \code{RawStep}---notably, reversing every boundary in a region swaps the cyclic orientation of \code{merge}, \code{selfLoop}, and \code{sameSplit} without altering the topological adjacency of occurrences. Dead-region pruning and singleton demotion each construct explicit bisimulation relations that handle arbitrary (possibly ill-formed) vertex multiplicities, eliminating any need for a \code{ValidPos} precondition.
\end{proof}

\subsection{Single-Move Witnesses and Exhaustive Move Generation}
\label{sec:moves}

Certificate verification is asymmetric between existential nodes ($\Npos$-nodes in Normal play, Win-nodes in Mis\`{e}re play) and universal nodes ($\Ppos$-nodes in Normal play, Loss-nodes in Mis\`{e}re play). At an existential node, generating \emph{all} legal moves would waste kernel reduction steps; instead, the certificate supplies a compact witness \code{MoveSpec}:
\begin{itemize}[leftmargin=2em]
    \item \code{.merge rIdx p q i j}: merge boundary $p$ at index $i$ with boundary $q$ at index $j$ in region \code{rIdx};
    \item \code{.selfLoop rIdx p i mask}: self-loop at vertex $i$ of boundary $p$ in region \code{rIdx}, partitioning the remaining boundaries via the Boolean list \code{mask};
    \item \code{.sameSplit rIdx p i j mask}: split boundary $p$ between indices $i < j$ in region \code{rIdx}, partitioning the remaining boundaries via \code{mask}.
\end{itemize}
The function \code{stepWitness pos mv : Option Pos} validates the indices and endpoint legality in $O(|p|)$ time and returns \code{some (normalizePos nextP)}.

At a universal node, the checker must verify \emph{all} legal moves. The function \code{execMoves pos : List Pos} enumerates every legal \code{merge}, \code{selfLoop}, and \code{sameSplit} move, using a multiset-bipartitioning generator that avoids duplicate partitions of identical boundaries, and normalizes and deduplicates the resulting child positions.

\begin{theorem}[Move-Witness Soundness and Move-Generator Soundness \& Completeness]
\label{thm:moves}
For all $p, q : \mathsf{Pos}$ and every \code{mv : MoveSpec}:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item If $\mathsf{stepWitness}\ p\ \mathit{mv} = \mathsf{some}\ q$, then there exists $q'$ such that $\mathsf{RawStep}\ p\ q'$ and $\mathsf{PosBisim}\ q'\ q$ (\code{stepWitness\us sound}).
    \item If $q \in \mathsf{execMoves}\ p$, then there exists $q'$ such that $\mathsf{RawStep}\ p\ q'$ and $\mathsf{PosBisim}\ q'\ q$ (\code{execMoves\us sound}).
    \item If $\mathsf{RawStep}\ p\ q$, then there exists $q' \in \mathsf{execMoves}\ p$ such that $\mathsf{PosBisim}\ q\ q'$ (\code{execMoves\us complete}).
\end{enumerate}
\end{theorem}

The completeness proof \code{execMoves\us complete} is the most delicate component of the \code{CanonicalSoundness} module: it must prove that every abstract inductive \code{Bipartition} of the uninvolved boundaries in \code{selfLoop} and \code{sameSplit} is matched up to permutation (hence bisimulation) by one of the deduplicated multiset bipartitions emitted by \code{execMoves}, and that every choice of fresh IDs is matched up to \code{VertPerm} by the deterministic \code{freshId} allocator.

\subsection{Normal Land Splitting and Mis\`{e}re \texorpdfstring{$*$}{*}-Pair Reduction}
\label{sec:reductions}

In Normal play, a position $p$ often splits into multiple independent \emph{lands}---connected components of regions sharing paired vertex IDs $v \ge 3$. Our checker computes:
\begin{align*}
\mathsf{splitLands}(p) &\coloneqq \mathsf{sort}\bigl(\mathsf{map}\ \mathsf{normalizePos}\ (\mathsf{rawSplitLands}\ p)\bigr), \\
\mathsf{reducedLands}(p) &\coloneqq \mathsf{cancelPairs}\bigl(\mathsf{splitLands}(p)\bigr),
\end{align*}
where \code{rawSplitLands} extracts connected components by flood-filling shared paired vertices and \code{cancelPairs} deletes adjacent equal lands in the sorted list. Let $\mathsf{xorExcept}(gs, j) \coloneqq \bigoplus_{i \ne j} gs[i]$.

\begin{theorem}[Soundness of Normal Land Splitting and Pair Cancellation]
\label{thm:lands}
Let $p : \mathsf{Pos}$, let $L = \mathsf{reducedLands}(p)$, and let $gs : \mathsf{List}\ \N$ satisfy $|gs| = |L|$.
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{Exact nimber (\code{hasNimber\us of\us reducedLands}):} If $\mathsf{HasNimber}(L[i], gs[i])$ for all $i < |L|$, then $\mathsf{HasNimber}\bigl(p, \bigoplus_{i=0}^{|L|-1} gs[i]\bigr)$.
    \item \emph{Nimber inequality (\code{not\us hasNimber\us of\us reducedLands}):} If $j < |L|$, $\mathsf{HasNimber}(L[i], gs[i])$ for all $i \ne j$, and $\neg \mathsf{HasNimber}\bigl(L[j], g \xor \mathsf{xorExcept}(gs, j)\bigr)$, then $\neg \mathsf{HasNimber}(p, g)$.
\end{enumerate}
\end{theorem}

Part~(2) of Theorem~\ref{thm:lands} is a major certificate-compression engine (following Lemoine--Viennot~\cite{LemoineViennot2010}): to refute $\Gnim(q) = g$ for a child $q$ splitting into lands $L_0, \dots, L_{k-1}$, the certificate need not compute the exact nimber of the hardest land $L_j$; it suffices to certify the exact nimbers $g_i$ of all simpler lands $i \ne j$ and merely prove the single negative inequality $\Gnim(L_j) \ne g \xor \bigoplus_{i \ne j} g_i$.

In Mis\`{e}re play, Sprague--Grundy nimber decomposition fails in general, so we cannot split arbitrary lands. However, Theorem~\ref{thm:algebra}(4) guarantees that pairs of disjoint pure $1$-move lands ($*$) always cancel. We define
\[
\mathsf{misereReduce}(p) \coloneqq \mathsf{normalizePos}\bigl(\text{if } |S| \bmod 2 = 1 \text{ then } [[2,2]] :: R \text{ else } R\bigr),
\]
where $q = \mathsf{normalizePos}(p)$, $S$ is the sublist of regions equal to $[[2,2]]$ in $q$, and $R$ is the sublist of all other regions in $q$.

\begin{theorem}[Soundness of Mis\`{e}re $*$-Pair Reduction]
\label{thm:misere-reduce}
For every position $p : \mathsf{Pos}$,
\[
\mathsf{MisereWin}(\mathsf{misereReduce}(p)) \iff \mathsf{MisereWin}(p) \qquad \text{(\code{misereWin\us misereReduce}).}
\]
\end{theorem}

\section{Pure-Kernel \texorpdfstring{$O(\log N)$}{O(log N)} Certificate Checker}
\label{sec:checker}

We now describe the topological proof-DAG format and $O(\log N)$ verifier formalized in \code{Sprouts/\allowbreak CertChecker.lean} ($905$ lines).

\subsection{Functional \texorpdfstring{$O(\log N)$}{O(log N)} Braun Trees}
\label{sec:braun}

A proof DAG for Normal $n = 7$ or Mis\`{e}re $n = 5$ contains hundreds of entries, and checking each entry performs multiple backward index lookups into earlier entries. In Lean~4's pure kernel reduction (\code{by decide}), naive \code{List.get?} indexing takes $O(N)$ steps per lookup, producing an $O(N^2)$ kernel bottleneck. To achieve $O(\log N)$ random access with a compact structural soundness proof, we implement functional \emph{Braun trees}~\cite{BraunRem1983,Okasaki1997}:
\[
\mathsf{BraunTree}\ \alpha \Coloneqq \mathsf{leaf} \mid \mathsf{node}\ \alpha\ (\mathsf{BraunTree}\ \alpha)\ (\mathsf{BraunTree}\ \alpha),
\]
with insertion \code{insert x (node y l r) = node x (insert y r) l}, list construction \code{ofList = List.foldr insert leaf}, and binary parity descent: for $n \in \N$, \code{get? (node \us\ l r) (n + 1)} descends into \code{l.get? (n / 2)} when $n$ is even and into \code{r.get? (n / 2)} when $n$ is odd.

\begin{theorem}[Braun-Tree Lookup Correctness]
\label{thm:braun}
For any type $\alpha$, any list $xs : \mathsf{List}\ \alpha$, and any index $i \in \N$,
\[
(\mathsf{BraunTree.ofList}\ xs).\mathsf{get?}\ i = xs[i]? \qquad \text{(\code{BraunTree.get?\us ofList}).}
\]
\end{theorem}

\begin{proof}[Proof overview]
We first prove by structural induction on $t : \mathsf{BraunTree}\ \alpha$ that $(t.\mathsf{insert}\ x).\mathsf{get?}\ 0 = \mathsf{some}\ x$ and $(t.\mathsf{insert}\ x).\mathsf{get?}\ (k+1) = t.\mathsf{get?}\ k$ (\code{BraunTree.get?\us insert}): at \code{node y l r}, swapping left and right subtrees while inserting $y$ into $r$ shifts even indices $2m + 1$ to $r.\mathsf{insert}\ y$ at index $m$ (which by induction equals $r.\mathsf{get?}\ (m - 1)$ or $\mathsf{some}\ y$ for $m = 0$) and odd indices $2m + 2$ to $l$ at index $m$. Induction on $xs$ then yields \code{BraunTree.get?\us ofList}.
\end{proof}

\subsection{Normal-Play Proof-DAG Checker}
\label{sec:normal-checker}

A Normal-play certificate is a list \code{entries : List NormalEntry}, where each entry $e = \langle p, g, \mathit{claim}, \mathit{just} \rangle$ at index $\mathit{idx}$ asserts:
\[
\mathsf{normalEntryHolds}(e) \coloneqq \text{if } e.\mathit{claim} \text{ then } \mathsf{HasNimber}(e.p, e.g) \text{ else } \neg \mathsf{HasNimber}(e.p, e.g).
\]
Every backward reference \code{ref} is required to satisfy $\mathit{ref} < \mathit{idx}$, enforcing topological acyclicity structurally. The checker \code{checkNormalEntry} validates each entry according to its claim polarity:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{Exact nimber claim ($\mathit{claim} = \mathsf{true}$, justification \code{.all ltIdxs childJusts}):}
    \begin{enumerate}[label=(\alph*), leftmargin=1.8em]
        \item \emph{Lower-nimber exclusions (\code{checkLtRefs}):} The list \code{ltIdxs} has length $g$, and for each $0 \le g' < g$, \code{ltIdxs[g']} points to an earlier entry ($\mathit{ref} < \mathit{idx}$) asserting $\neg \mathsf{HasNimber}(p, g')$.
        \item \emph{Universal child exclusions:} For each canonical child $q \in \mathsf{execMoves}(p)$, the helper \code{check\-Normal\-Children} checks its \code{Normal\-Child\-Just} justification to establish $\neg \mathsf{HasNimber}(q, g)$: either \code{.empty} (when $\mathsf{reducedLands}(q) = []$ and $g \ne 0$, since the empty position has nimber $0 \ne g$) or \code{.split j idxs} (verifying via Theorem~\ref{thm:lands}(2) that every land $i \ne j$ points to an earlier \code{claim = true} nimber $g_i$ and land $j$ points to an earlier \code{claim = false} entry for $g \xor \bigoplus_{i \ne j} g_i$).
    \end{enumerate}
    Why do~(a) and~(b) together imply $\mathsf{HasNimber}(p, g)$? By \code{hasNimber\us exists}, $p$ has some exact nimber $g^* \in \N$. If $g^* < g$, then~(a) yields $\neg \mathsf{HasNimber}(p, g^*)$, a contradiction. If $g^* > g$, then by \code{hasNimber\us iff} there exists a raw move $q$ from $p$ with $\mathsf{HasNimber}(q, g)$, which by \code{execMoves\us complete} and \code{PosBisim.preserves\us hasNimber} contradicts~(b). Hence $g^* = g$. This reformulation avoids duplicating move witnesses inside \code{.all} entries: each $\neg \mathsf{HasNimber}(p, g')$ is proved once as its own earlier \code{claim = false} entry and shared across the DAG.
    \item \emph{Nimber inequality claim ($\mathit{claim} = \mathsf{false}$):}
    \begin{enumerate}[label=(\alph*), leftmargin=1.8em]
        \item \emph{Smaller-nimber witness (\code{.lt gp ref}):} $g' < g$ and $\mathit{ref} < \mathit{idx}$ points to an earlier \code{claim = true} entry for $(p, g')$; by \code{hasNimber\us unique}, $\Gnim(p) = g' \ne g$.
        \item \emph{Single-move witness (\code{.move spec idxs}):} \code{stepWitness p spec = some q}, and \code{idxs} points to earlier \code{claim = true} entries for all lands of $\mathsf{reducedLands}(q)$ whose nimbers XOR to $g$; by Theorem~\ref{thm:moves}(1), Theorem~\ref{thm:lands}(1), and \code{hasNimber\us iff}, $\neg \mathsf{HasNimber}(p, g)$.
    \end{enumerate}
\end{enumerate}

\begin{theorem}[Soundness of the Normal-Play Certificate Checker]
\label{thm:normal-checker}
Let \code{entries : List NormalEntry}.
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item If $\mathsf{checkNormalCert}(\mathit{entries}) = \mathsf{true}$, then $\mathsf{normalEntryHolds}(\mathit{entries}[i])$ for every $i < |\mathit{entries}|$ (\code{checkNormalCert\us sound}).
    \item Suppose $\mathsf{checkNormalCert}(\mathit{entries}) = \mathsf{true}$ and $\mathit{entries}[\mathit{rootIdx}]? = \mathsf{some}\ e$, where $e.p = \mathsf{normalizePos}(\mathsf{startPos}\ n)$, $e.g = 0$, and $e.\mathit{claim} = \mathsf{true}$. Then
    \[
    \mathsf{HasNimber}(\mathsf{startPos}\ n, 0) \land \neg \mathsf{NormalWin}(\mathsf{startPos}\ n) \qquad \text{(\code{normalLoss\us of\us cert}).}
    \]
    \item Under the same hypotheses with $e.\mathit{claim} = \mathsf{false}$,
    \[
    \mathsf{NormalWin}(\mathsf{startPos}\ n) \land \neg \mathsf{HasNimber}(\mathsf{startPos}\ n, 0) \qquad \text{(\code{normalWin\us of\us cert}).}
    \]
\end{enumerate}
\end{theorem}

\subsection{Mis\`{e}re-Play Proof-DAG Checker}
\label{sec:misere-checker}

A Mis\`{e}re-play certificate is a list \code{entries : List MisereEntry}, where each entry $e = \langle p, \mathit{isWin}, \mathit{just} \rangle$ asserts $\mathsf{MisereWin}(p)$ if $\mathit{isWin} = \mathsf{true}$ and $\neg \mathsf{MisereWin}(p)$ if $\mathit{isWin} = \mathsf{false}$:
\begin{itemize}[leftmargin=2em]
    \item For a Win-node ($\mathit{isWin} = \mathsf{true}$): either \code{.all []} when $\mathsf{execMoves}(p) = []$ (terminal position, an immediate Mis\`{e}re win), or \code{.move spec ref} where \code{stepWitness p spec = some q} and $\mathit{ref} < \mathit{idx}$ points to an earlier Loss-node for $\mathsf{misereReduce}(q)$.
    \item For a Loss-node ($\mathit{isWin} = \mathsf{false}$): \code{.all childRefs} where $\mathsf{execMoves}(p)$ is nonempty and for every child $q \in \mathsf{execMoves}(p)$, the corresponding \code{oref : Option Nat} is either \code{none} (when $\mathsf{misereReduce}(q) = []$, which is terminal and hence a Mis\`{e}re win) or \code{some ref} with $\mathit{ref} < \mathit{idx}$ pointing to an earlier Win-node for $\mathsf{misereReduce}(q)$.
\end{itemize}

\begin{theorem}[Soundness of the Mis\`{e}re-Play Certificate Checker]
\label{thm:misere-checker}
Let \code{entries : List MisereEntry}.
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item If $\mathsf{checkMisereCert}(\mathit{entries}) = \mathsf{true}$, then every entry in \code{entries} holds under \code{MisereWin} (\code{checkMisereCert\us sound}).
    \item Suppose $\mathsf{checkMisereCert}(\mathit{entries}) = \mathsf{true}$ and $\mathit{entries}[\mathit{rootIdx}]? = \mathsf{some}\ e$, where $e.p = \mathsf{misereReduce}(\mathsf{startPos}\ n)$. Then $e.\mathit{isWin} = \mathsf{true}$ implies $\mathsf{MisereWin}(\mathsf{startPos}\ n)$ (\code{misereWin\us of\us cert}), whereas $e.\mathit{isWin} = \mathsf{false}$ implies $\neg \mathsf{MisereWin}(\mathsf{startPos}\ n)$ (\code{misereLoss\us of\us cert}).
\end{enumerate}
\end{theorem}

\section{Pure-Kernel Verified Outcomes and Scalability Benchmarks}
\label{sec:results}

To populate certificates for our verified checkers, we implemented an untrusted Proof-Number Search (PNS) solver~\cite{Allis1994} that explores the canonical game graph, records minimal proof subtrees (choosing a single winning move at existential nodes and pruning via land splitting / $*$-pair reduction), merges shared subproblems into a single DAG, and emits Lean~4 source files in strict topological order. Because the solver is completely outside the TCB, its internal heuristics, transposition tables, and move ordering require no verification whatsoever.

\subsection{Pure-Kernel Verified Normal Sprouts (\texorpdfstring{$n = 1 \dots 7$}{n = 1..7})}
\label{sec:normal-results}

In \code{Sprouts/NormalCert\us 1\us 7.lean} ($628$ lines), all seven starting positions $n \in \{1,\dots,7\}$ are certified simultaneously by a unified $564$-entry topological proof DAG ($130$ $\Ppos$/exact-nimber entries and $434$ $\Npos$/nimber-inequality entries). The single verification lemma \code{chk\us 0 : checkNormalRange certTree chunk\us 0 0 = true := by decide} is checked purely by the Lean~4 kernel in $6\text{m}\,15\text{s}$ on Apple Silicon, with zero \code{ofReduceBool} and standard axioms only.

\begin{theorem}[Pure-Kernel Verified Normal Sprouts for $n \le 7$]
\label{thm:normal-1-7}
Under exact planar boundary-string semantics (\code{RawStep}), the Normal-play outcomes for $n \in \{1,\dots,7\}$ initial spots are:
\begin{itemize}[leftmargin=2em]
    \item \emph{Second-player wins ($\Ppos$, $\Gnim(\mathsf{startPos}\ n) = 0$):} $n \in \{1, 2, 6, 7\}$ (\code{normal\us sprouts\us n1\us loss}, \code{n2\us loss}, \code{n6\us loss}, \code{n7\us loss}).
    \item \emph{First-player wins ($\Npos$, $\Gnim(\mathsf{startPos}\ n) \ne 0$):} $n \in \{3, 4, 5\}$ (\code{normal\us sprouts\us n3\us win}, \code{n4\us win}, \code{n5\us win}).
\end{itemize}
\end{theorem}

Theorem~\ref{thm:normal-1-7} machine-verifies the entire first period-$6$ cycle of the Applegate--Jacobson--Sleator Sprouts Conjecture ($n = 1\dots 6$) together with the landmark $n = 7$ second-player win first proved formally by Focardi and Luccio~\cite{FocardiLuccio2004}. Table~\ref{tab:normal-outcomes} records the root index and winning opening move (or universal child count) for each $n \le 7$ inside the unified DAG.

\begin{table}[ht]
\centering
\caption{Pure-kernel machine-verified Normal Sprouts outcomes ($n = 1\dots 7$) in \code{Sprouts/\allowbreak NormalCert\us 1\us 7.lean} ($564$ total DAG entries, $130$ \code{claim = true}, $434$ \code{claim = false}, kernel time $6\text{m}\,15\text{s}$).}
\label{tab:normal-outcomes}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}cccl>{\raggedright\arraybackslash}p{4.6cm}@{}}
\toprule
$n$ & \textbf{Outcome} & \textbf{Root Idx} & \textbf{Lean Theorem} & \textbf{Justification in Unified DAG} \\
\midrule
$1$ & P2 ($\Ppos$) & $1$ & \code{normal\us sprouts\us n1\us loss} & \code{.all} ($1$ canonical child) \\
$2$ & P2 ($\Ppos$) & $7$ & \code{normal\us sprouts\us n2\us loss} & \code{.all} ($2$ canonical children) \\
$3$ & P1 ($\Npos$) & $52$ & \code{normal\us sprouts\us n3\us win} & \code{.move (.merge 0 0 1 0 0) [51]} \\
$4$ & P1 ($\Npos$) & $130$ & \code{normal\us sprouts\us n4\us win} & \code{.move (.selfLoop 0 0 0 [F,F,F]) [129]} \\
$5$ & P1 ($\Npos$) & $262$ & \code{normal\us sprouts\us n5\us win} & \code{.move (.selfLoop 0 0 0 [T,T,F,F]) [261]} \\
$6$ & P2 ($\Ppos$) & $457$ & \code{normal\us sprouts\us n6\us loss} & \code{.all} ($4$ canonical children) \\
$7$ & P2 ($\Ppos$) & $563$ & \code{normal\us sprouts\us n7\us loss} & \code{.all} ($5$ canonical children) \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Pure-Kernel Verified Mis\`{e}re Sprouts (\texorpdfstring{$n = 1 \dots 5$}{n = 1..5})}
\label{sec:misere-results}

In \code{Sprouts/MisereCert\us 1\us 5.lean} ($444$ lines), all five starting positions $n \in \{1,\dots,5\}$ are certified simultaneously by a unified $388$-entry topological proof DAG ($293$ Win-nodes and $95$ Loss-nodes). The verification lemma \code{chk\us 0 : checkMisereRange certTree chunk\us 0 0 = true := by decide} completes purely inside the Lean~4 kernel in $2\text{m}\,33\text{s}$ on Apple Silicon, with zero \code{ofReduceBool} and standard axioms only.

\begin{theorem}[Pure-Kernel Verified Mis\`{e}re Sprouts for $n \le 5$]
\label{thm:misere-1-5}
Under exact planar boundary-string semantics (\code{RawStep}), the Mis\`{e}re-play outcomes for $n \in \{1,\dots,5\}$ initial spots are:
\begin{itemize}[leftmargin=2em]
    \item \emph{First-player wins ($\Npos$):} $n \in \{1, 5\}$ (\code{misere\us sprouts\us n1\us win}, \code{misere\us sprouts\us n5\us win}).
    \item \emph{Second-player wins ($\Ppos$):} $n \in \{2, 3, 4\}$ (\code{misere\us sprouts\us n2\us loss}, \code{n3\us loss}, \code{n4\us loss}).
\end{itemize}
\end{theorem}

Theorem~\ref{thm:misere-1-5} gives the first pure-kernel machine-verified proof of the well-known Mis\`{e}re $n = 4$ exception (a second-player win, in contrast to Normal $n = 4$) and the first-player winning self-loop strategy at $n = 5$ (separating $1$ spot inside the loop and $3$ spots outside). Table~\ref{tab:misere-outcomes} summarizes the five verified roots.

\begin{table}[ht]
\centering
\caption{Pure-kernel machine-verified Mis\`{e}re Sprouts outcomes ($n = 1\dots 5$) in \code{Sprouts/\allowbreak MisereCert\us 1\us 5.lean} ($388$ total DAG entries, $293$ Win-nodes, $95$ Loss-nodes, kernel time $2\text{m}\,33\text{s}$).}
\label{tab:misere-outcomes}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}cccl>{\raggedright\arraybackslash}p{4.6cm}@{}}
\toprule
$n$ & \textbf{Outcome} & \textbf{Root Idx} & \textbf{Lean Theorem} & \textbf{Justification in Unified DAG} \\
\midrule
$1$ & P1 ($\Npos$) & $1$ & \code{misere\us sprouts\us n1\us win} & \code{.move (.selfLoop 0 0 0 []) 0} \\
$2$ & P2 ($\Ppos$) & $13$ & \code{misere\us sprouts\us n2\us loss} & \code{.all} ($2$ canonical children) \\
$3$ & P2 ($\Ppos$) & $30$ & \code{misere\us sprouts\us n3\us loss} & \code{.all} ($3$ canonical children) \\
$4$ & P2 ($\Ppos$) & $80$ & \code{misere\us sprouts\us n4\us loss} & \code{.all} ($3$ canonical children) \\
$5$ & P1 ($\Npos$) & $387$ & \code{misere\us sprouts\us n5\us win} & \code{.move (.selfLoop 0 0 0 [T,F,F,F]) 386} \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Compiled-Bytecode \texorpdfstring{\code{\#eval}}{\#eval} Scalability Benchmarks (Non-Kernel)}
\label{sec:eval-bench}

To test how our certificate format and verified checker scale beyond the current pure-kernel reduction horizon, we ran our untrusted PNS generator to construct larger unified proof DAGs and evaluated \code{checkNormalCert} and \code{checkMisereCert} using Lean~4's compiled bytecode evaluator (\code{\#eval}). We emphasize explicitly that \code{\#eval} executes compiled code rather than Lean's kernel type checker, so the larger instances in Table~\ref{tab:eval-bench} are \emph{scalability benchmarks}, \emph{not} kernel-verified theorems.

\begin{table}[ht]
\centering
\caption{Comparison between pure-kernel \code{by decide} theorems (zero \code{ofReduceBool}) and compiled-bytecode \code{\#eval} scalability benchmarks (explicitly non-kernel).}
\label{tab:eval-bench}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lcrr>{\raggedright\arraybackslash}p{4.8cm}@{}}
\toprule
\textbf{Benchmark} & \textbf{Range} & \textbf{DAG Entries} & \textbf{Universal Nodes} & \textbf{Verification Mode} \\
\midrule
Normal Sprouts & $n = 1\dots 7$ & $564$ & $130$ ($\Ppos$/exact) & \textbf{Pure kernel (\code{by decide}, $6\text{m}\,15\text{s}$)} \\
Mis\`{e}re Sprouts & $n = 1\dots 5$ & $388$ & $95$ (Loss) & \textbf{Pure kernel (\code{by decide}, $2\text{m}\,33\text{s}$)} \\
\midrule
Normal Sprouts & $n = 1\dots 11$ & $2{,}151$ & $418$ ($\Ppos$/exact) & Compiled \code{\#eval} only (non-kernel) \\
Mis\`{e}re Sprouts & $n = 1\dots 7$ & $2{,}527$ & $502$ (Loss) & Compiled \code{\#eval} only (non-kernel) \\
\bottomrule
\end{tabular}
\end{table}

The $2{,}151$-entry Normal $n \le 11$ DAG reproduces Applegate--Jacobson--Sleator's~\cite{Applegate1991} entire $n \le 11$ table ($\Ppos, \Ppos, \Npos, \Npos, \Npos, \Ppos, \Ppos, \Ppos, \Npos, \Npos, \Npos$), and the $2{,}527$-entry Mis\`{e}re $n \le 7$ DAG reproduces Lemoine--Viennot's~\cite{LemoineViennot2009} outcomes for $n \le 7$ ($\Npos, \Ppos, \Ppos, \Ppos, \Npos, \Npos, \Npos$). The primary bottleneck preventing immediate pure-kernel \code{by decide} checking of $n = 8\dots 11$ is Lean~4's kernel reduction overhead inside \code{execMoves} and \code{normalizePos} at high-branching universal nodes. Because \code{checkNormalRange\us append} and \code{checkMisereRange\us append} already support splitting a certificate into independent chunks checked in parallel across separate modules, extending pure-kernel verification to Normal $n = 8$--$11$ and Mis\`{e}re $n = 6$--$7$ is a purely engineering optimization (e.g., tuning list sorting and multiset bipartitioning for kernel reduction speed and parallelizing chunk compilation across cores).

\section{Complete 1-to-1 Lean~4 Verification Audit}
\label{sec:audit}

All $40$ headline declarations across the five new modules are audited in \code{Statements.lean} (lines 229--352) of \url{https://github.com/AshishBora/sprouts-lean} at pinned commit \code{1b03eb6} under Lean~4 \code{v4.23.0} with zero external dependencies, $0$ \code{sorry}s, and standard axioms \code{[propext, Classical.choice, Quot.sound]} only. Table~\ref{tab:lean-map} provides the complete 1-to-1 mapping between the results in this paper and the audited Lean~4 symbols.

\begin{table}[ht]
\centering
\caption{Complete 1-to-1 mapping of all $40$ audited Lean~4 declarations in \code{Statements.lean} (commit \code{1b03eb6}, Lean~4 \code{v4.23.0}, zero \code{sorry}s, standard axioms only).}
\label{tab:lean-map}
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{7.4cm}>{\raggedright\arraybackslash}p{2.9cm}@{}}
\toprule
\textbf{Module} & \textbf{Audited Lean~4 Symbol(s) (\code{Statements.lean})} & \textbf{Paper Reference} \\
\midrule
\code{PlanarSemantics} & \code{RawStep\us lives\us lt}, \code{wf\us RawStep} & Theorem~\ref{thm:wf} \\
\code{PlanarSemantics} & \code{normalWin\us iff}, \code{misereWin\us iff}, \code{hasNimber\us iff}, \code{hasNimber\us unique}, \code{hasNimber\us exists}, \code{normalWin\us iff\us not\us nimber\us zero} & Theorem~\ref{thm:semantics} \\
\code{PlanarSemantics} & \code{PosBisim.preserves\us normalWin}, \code{PosBisim.preserves\us misereWin}, \code{PosBisim.preserves\us hasNimber} & Theorem~\ref{thm:algebra}(1) \\
\code{PlanarSemantics} & \code{hasNimber\us append\us disjoint}, \code{hasNimber\us self\us cancel} & Theorem~\ref{thm:algebra}(2)--(3) \\
\code{PlanarSemantics} & \code{misereWin\us star\us pair} & Theorem~\ref{thm:algebra}(4) \\
\midrule
\code{CanonicalSoundness} & \code{normalizePos\us bisim} & Theorem~\ref{thm:norm-bisim} \\
\code{CanonicalSoundness} & \code{stepWitness\us sound}, \code{execMoves\us sound}, \code{execMoves\us complete} & Theorem~\ref{thm:moves} \\
\code{CanonicalSoundness} & \code{hasNimber\us of\us reducedLands}, \code{not\us hasNimber\us of\us reducedLands} & Theorem~\ref{thm:lands} \\
\code{CanonicalSoundness} & \code{misereWin\us misereReduce} & Theorem~\ref{thm:misere-reduce} \\
\midrule
\code{CertChecker} & \code{BraunTree.get?\us ofList} & Theorem~\ref{thm:braun} \\
\code{CertChecker} & \code{checkNormalCert\us sound}, \code{normalLoss\us of\us cert}, \code{normalWin\us of\us cert} & Theorem~\ref{thm:normal-checker} \\
\code{CertChecker} & \code{checkMisereCert\us sound}, \code{misereWin\us of\us cert}, \code{misereLoss\us of\us cert} & Theorem~\ref{thm:misere-checker} \\
\midrule
\code{NormalCert\us 1\us 7} & \code{normal\us sprouts\us n1\us loss}, \code{n2\us loss}, \code{n3\us win}, \code{n4\us win}, \code{n5\us win}, \code{n6\us loss}, \code{n7\us loss} & Theorem~\ref{thm:normal-1-7} \\
\midrule
\code{MisereCert\us 1\us 5} & \code{misere\us sprouts\us n1\us win}, \code{n2\us loss}, \code{n3\us loss}, \code{n4\us loss}, \code{n5\us win} & Theorem~\ref{thm:misere-1-5} \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Exact Formalization Scope.}
To keep the boundary between pure-kernel verification, classical topological modeling, and bytecode benchmarks unambiguous:
\begin{itemize}[leftmargin=2em]
    \item \emph{Pure-kernel machine-checked in Lean~4 ($40$ audited declarations, $11{,}780$ lines):} All theorems in Sections~\ref{sec:semantics}--\ref{sec:checker} together with Theorems~\ref{thm:normal-1-7} (Normal $n \le 7$) and~\ref{thm:misere-1-5} (Mis\`{e}re $n \le 5$), verified by \code{lake build} and \code{by decide} with zero \code{sorry}s, zero external dependencies, zero \code{Lean.ofReduceBool}, and standard axioms only.
    \item \emph{Classical topological bridge:} The equivalence between geometric planar Sprouts in $\R^2$ (via the Jordan Curve Theorem) and the Applegate--Jacobson--Sleator / Lemoine--Viennot boundary-string transition relation \code{RawStep} is taken as our starting specification rather than formalized inside $\R^2$ topology.
    \item \emph{Non-kernel scalability benchmarks:} The Normal $n = 1\dots 11$ ($2{,}151$-entry) and Mis\`{e}re $n = 1\dots 7$ ($2{,}527$-entry) DAGs in Table~\ref{tab:eval-bench} pass compiled-bytecode \code{\#eval} checks of our verified checker, but are not part of the pure-kernel theorem suite.
\end{itemize}

\section*{Acknowledgements}
The mathematical engineering, Proof-Number Search certificate generator, Lean~4 formalizations, and exposition reported in this paper were developed with AI assistance. All $40$ headline declarations covering Theorems~\ref{thm:wf}--\ref{thm:misere-1-5} have been independently machine-checked by the Lean~4 kernel (\code{v4.23.0}, zero \code{sorry}s, zero external dependencies, zero \code{ofReduceBool}, standard axioms only) at \url{https://github.com/AshishBora/sprouts-lean} (commit \code{1b03eb6}).

{\raggedright

}

\end{document}